\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\hypersetup{pdftitle={Exact minimum distance on Boolean slices and skeleton codes over arbitrary abelian groups},pdfauthor={Eren Ercan}}
\title[Polynomial support]{Exact minimum distance on Boolean slices and skeleton codes over arbitrary abelian groups}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We determine the minimum support of a nonzero degree-$d$ polynomial with values in any nonzero abelian group on every Boolean slice. Writing $t=\min(k,n-k)$, for $d<t$ the answer is $\binom{n-d}{t-d}$ if $n\ne2k$ and $2\binom{n-d-1}{k}$ if $n=2k$. For $d\ge t$ it is one. On the balanced layer we compute the first $k+2$ generalized weights in degree $k-1$ and classify all minimum words in degree $k-2$ for $k\ge4$. We also determine the minimum nonvanishing probability under decreasing weights on hereditary families. For binary skeleton evaluation codes this attains the upper bound of Berg and Wakefield, including its constant term.
\end{abstract}
\maketitle
\tableofcontents
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{I. The Boolean slice}}\begin{center}\large\bfseries I. The Boolean slice\end{center}\nopagebreak\label{partI}

\section{Distance on a fixed layer}
For \(0\le k\le n\), let \(\Omega_{n,k}=\{S\subseteq[n]:|S|=k\}\). For a
nonzero abelian group \(G\), a polynomial function of degree at most
\(d\) on this set has the form \[
 f(S)=\sum_{\substack{A\subseteq S\\|A|\le d}}c_A,\qquad c_A\in G.
\] Write \(D(n,k,d;G)\) for the smallest cardinality of the support of a
function in this class that is nonzero somewhere on \(\Omega_{n,k}\).
This is also the least distance between two distinct polynomial
functions. Thus uniform sampling without replacement detects an
inequality between two such functions with probability at least
\(D(n,k,d;G)/\binom nk\).

\subsection{Exact distance}\label{exact-distance}

\begin{theorem}\label{index:theorem-92001}\label{distance} Put \(t=\min(k,n-k)\). For every nonnegative integer
\(d\) and every nonzero abelian group \(G\), \[
 D(n,k,d;G)=
 \begin{cases}
  1 & d\ge t,\\
  \binom{n-d}{t-d} & d<t,\quad n\ne 2k,\\
  2\binom{n-d-1}{k} & d<t,\quad n=2k .
 \end{cases}
\] For $d\ge t$ a single point indicator attains equality. For $d<t$ on an unbalanced slice a monomial in \(d\) indicators of the less
frequent symbol attains equality. For $d<t$ on the balanced slice fix \(d+1\)
positions. The function supported where those bits are all equal, with
opposite endpoint values weighted by the signs below, attains equality.

\end{theorem}
Dumer and Kapralova~\cite{slice0} established this exact formula for binary-valued
polynomials using a recursive analysis of spherically punctured
Reed--Muller codes. Their balanced extremizer is the sum modulo two of
the two endpoint indicators on a block. Amireddy, Behera, Srinivasan and
Sudan~\cite{Amireddy} established a near-optimal distance theorem for arbitrary abelian
groups in 2025, including an additive \(1/n\) bound in degree one. Their
general estimate has a relative error and an upper restriction on \(d\)
in terms of \(t\). The proof below retains the exact binary answer for
every coefficient group. In the exceptional induction step it uses
disjointness in the odd graph, together with the sign of the highest
homogeneous part under complementation.

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lcc@{}}\toprule First two bits & Number of three-subsets of $[6]$ & $f$\\\midrule
$00$ & $4$ & $g$\\
$01$ or $10$ & $12$ & $0$\\
$11$ & $4$ & $-g$\\\bottomrule\end{tabular}}
\caption{For $(n,k,d)=(6,3,1)$ set $f=g-x_1g-x_2g$ with $g\ne0$ in the coefficient group. The eight endpoints attain the bound even when $g=-g$. A single coordinate indicator has support ten.}\label{fig:balanced}
\end{figure}

\subsection{Rank and shortening}\label{rank-and-shortening}

Write \(V_{n,k,d}(K)\) for the evaluation space with values in a field
\(K\). Complementing all coordinates preserves its degree filtration.
\begin{lemma}[Rank and shortening]\label{index:lemma-940001}\label{shorten}
For \(0\le d\le t\), \[
 \dim_K V_{n,k,d}(K)=\binom nd .
\]
For $0<d<t$, vanishing on one coordinate section reduces the degree
on the opposite section to at most $d-1$.
\end{lemma}
\begin{proof}
Indeed, over the rationals every monomial indexed by \(A\) with
\(|A|<d\) is a linear combination of the degree-\(d\) monomials since
their sum over the \(d\)-supersets of \(A\) evaluates to
\(\binom{k-|A|}{d-|A|}x_A\). This gives the upper bound. Over any field
the rank of the integer evaluation matrix is at most its rational rank,
by minors. For the reverse inequality, at \(d=t\) every point indicator
is a monomial in the indicators of the less frequent symbol. At \(d=0\)
the dimension is one. If \(0<d<t\), projection to \(x_i=0\) has image
\(V_{n-1,k,d}\), and its kernel contains \(x_i V_{n-1,k-1,d-1}\).
Induction on \(n\) and Pascal's identity give the lower bound and
equality. Consequently for $0<d<t$, if a word vanishes on one coordinate section, its
values on the opposite section have degree at most \(d-1\). Either
section may be used by complementing the coordinates. Wilson's dimension
formula~\cite{Wilson} is also Corollary 3.1 of Heged\H{u}s and R\'onyai~\cite{slice2}.
\end{proof}

\subsection{The exceptional induction
step}\label{the-exceptional-induction-step}

\begin{proof}[Proof of Theorem~\ref{distance}]
First take field coefficients. Replacing \(x\) by \(1-x\) allows
\(k\le n/2\). The case \(d\ge k\) has point indicators and the case
\(d=0\) has only constant words. For \(0<d<k\) choose any coordinate
\(i\) and put \(f_0=f|_{x_i=0}\), \(f_1=f|_{x_i=1}\). Induct on \(n\).

If \(n\ge2k+2\), the induction hypotheses for two nonzero restrictions
give \[
 |\mathrm{supp}\, f|\ge \binom{n-1-d}{k-d}+\binom{n-1-d}{k-1-d}
 =\binom{n-d}{k-d}.
\] If just \(f_1\) is nonzero, shortening gives the same lower bound
directly. If just \(f_0\) is nonzero, shortening gives
\(\binom{n-d}{k-d+1}\ge\binom{n-d}{k-d}\).

If \(n=2k\) and both sections are nonzero, each contributes at least
\(\binom{2k-d-1}{k}\). If one vanishes, the other has degree at most
\(d-1\) and contributes at least
\(\binom{2k-d}{k}\ge 2\binom{2k-d-1}{k}\).

Suppose now \(n=2k+1\), with \(\epsilon=(-1)^d\). For each coordinate
\(i\) and each \(S\) avoiding \(i\), write
\(c_iS=([n]\setminus\{i\})\setminus S\). If every \(i\) satisfies
\(f(S)=\epsilon f(c_iS)\) for all \(S\) avoiding \(i\), the support is
invariant under disjointness of \(k\)-sets. The Kneser graph
\(KG(2k+1,k)\) is connected. In fact two \(k\)-sets differing by a
single exchange have a common disjoint \(k\)-set, the complement of
their union, and single exchanges connect the whole layer. Hence a
nonzero \(f\) in this case has full support.

\begin{center}
\begin{minipage}[c]{0.36\linewidth}\centering
\begin{tikzpicture}[scale=.85,pt/.style={circle,draw=MidnightBlue,fill=white,inner sep=2pt,font=\small}]
\foreach \i/\a/\b in {0/12/35,1/34/25,2/15/24,3/23/14,4/45/13}{
 \coordinate (q\i) at ({90-72*\i}:2cm);
 \coordinate (r\i) at ({90-72*\i}:0.89cm);
}
\foreach \i in {0,1,2,3,4}{\pgfmathtruncatemacro{\j}{mod(\i+1,5)}\pgfmathtruncatemacro{\m}{mod(\i+2,5)}
 \draw[black!45] (q\i)--(q\j) (q\i)--(r\i) (r\i)--(r\m);}
\draw[MidnightBlue,very thick] (q0)--(q4)--(r4);
\foreach \i/\a/\b in {0/12/35,1/34/25,2/15/24,3/23/14,4/45/13}{
 \node[pt] at (q\i) {$\a$};\node[pt] at (r\i) {$\b$};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.58\linewidth}\small
\textbf{The odd graph in the first nontrivial case.}
In $KG(5,2)$, the label $12$ denotes $\{1,2\}$ and adjacent labels are disjoint.
The marked path $12,45,13$ realizes a one-element exchange in two disjointness
steps. On every edge the two endpoints are complementary in the four-element
set obtained by deleting the unique omitted index.
\end{minipage}
\end{center}

The symmetry relations also determine their coefficient group. The graph
contains an odd cycle. To see this, take cyclic intervals of \(k\)
consecutive residues modulo \(2k+1\), and advance the start by \(k\)
each time. This walks through \(2k+1\) distinct intervals, and
successive intervals are disjoint. Thus the group with one generator per
vertex and relations \(e_S=\epsilon e_T\) across every edge is
\(\mathbb Z\) for even \(d\) and \(\mathbb Z/2\) for odd \(d\). In
either parity the support conclusion holds for every coefficient group.

Otherwise choose \(i\) for which the equality fails. On the balanced
\(x_i=0\) section put \[
 g(x)=f_0(x)-\epsilon f_0(1-x).
\] The degree-\(d\) terms cancel, so \(g\) has degree at most \(d-1\).
Its nonzero support is closed under complementation because
\(g(1-x)=-\epsilon g(x)\). Fixing any remaining coordinate to one
selects one point from every complementary pair. On this section \(g\)
is nonzero, so induction on \(\Omega_{2k-1,k-1}\) gives at least
\(\binom{2k-d}{k}\) nonzero values. Every pair thus counted contains a
nonzero of \(f_0\). If \(f_1\) is also nonzero, it contributes at least
\(\binom{2k-d}{k+1}\) by induction on \(\Omega_{2k,k-1}\). Pascal's
identity now gives \(\binom{2k+1-d}{k+1}\), exactly the required count.
If \(f_1=0\), shortening on the balanced section gives
\(2\binom{2k-d}{k}\ge\binom{2k+1-d}{k+1}\).

For sharpness in the balanced case the polynomial \[
 \prod_{i=1}^{d+1}(1-x_i)-(-1)^{d+1}\prod_{i=1}^{d+1}x_i
\] has degree at most \(d\) because the two highest terms cancel. On the
balanced layer each of the two endpoint assignments occurs
\(\binom{2k-d-1}{k}\) times. The monomial and the point-indicator
constructions give sharpness in the other cases.

\par\smallskip\noindent\emph{Passage to abelian groups.}\label{all-abelian-groups}

Let \(E\) be the integral evaluation matrix, with points as rows and
monomials of degrees at most \(d\) as columns. Its Smith normal form has
all nonzero diagonal entries equal to one, since its ranks over
\(\mathbb Q\) and every prime field agree. Thus its integral image \(L\)
is a direct summand of \(\mathbb Z^{\Omega_{n,k}}\). Fix an integral
projection \(P\) onto \(L\). After application to coordinates in any
abelian group \(G\), the fixed space of \(P\) is precisely the image of
\(E\) with coefficients in \(G\). This follows from an integral
splitting of both the surjection onto \(L\) and the inclusion of \(L\)
into the ambient lattice, or directly from the Smith form.

Only finitely many coefficients occur in a word \(f\). In the finitely
generated group they span choose a cyclic primary or infinite cyclic
direct summand on which the projection of \(f\) is nonzero. The
projection has support contained in that of \(f\). Infinite cyclic
values embed into \(\mathbb Q\). For a word in \(\mathbb Z/p^a\),
multiply it by the last power of \(p\) that leaves it nonzero. Its
values now belong to \(p^{a-1}\mathbb Z/p^a\simeq\mathbb F_p\), and its
support has only decreased. Since \(P\) is integral, the resulting
nonzero \(\mathbb F_p\) word is still fixed by \(P\), so it belongs to
\(V_{n,k,d}(\mathbb F_p)\). The field lower bound follows for \(f\). All
the displayed upper bounds have words with integer values in
\(\{0,1,-1\}\), which give sharpness in \(G\) after replacing \(1\) by
any nonzero element of \(G\).
\end{proof}

\subsection{Hyperplane covers and stratified
sampling}\label{hyperplane-covers-and-stratified-sampling}

\begin{corollary}[Hyperplane covers]\label{index:corollary-940264} Over any field, a union of at most \(d\) affine
hyperplanes that leaves a point of \(\Omega_{n,k}\) uncovered leaves at
least \(D(n,k,d;G)\) points uncovered. Equality can be realized with
hyperplanes over every field.
\end{corollary}

\begin{proof}
The product of the hyperplane equations has degree at most \(d\). For an
unbalanced slice the extremizing monomial factors into coordinate
equations. For a balanced slice with \(d<t\), use the \(d\) equations
\(x_i+x_{i+1}=1\) on a chain of \(d+1\) positions. Their union misses
precisely the points with all the selected bits equal. For \(d\ge t\) a
point can be isolated using \(t\) coordinate hyperplanes. This gives the
whole extremal profile for partial hyperplane coverings, including the
single missing point treated by Amireddy, Behera, Srinivasan and Sudan.
\end{proof}

For example, among the \(\binom84=70\) four-subsets of an eight-element
set, any two affine hyperplanes that miss one point miss at least ten.
To attain ten use \(x_1+x_2=1\) and \(x_2+x_3=1\). Five missed subsets
contain all three marked elements, and five contain none. On the
adjacent layer \(\Omega_{9,4}\) the corresponding minimum is
\(\binom72=21\) of 126.

\begin{corollary}[Stratified sampling]\label{index:corollary-940285} In independent strata \(i=1,\ldots,m\), draw
uniformly \(k_i\) of the \(n_i\) available elements. Write
\(\delta_i(e)=D(n_i,k_i,e;G)/\binom{n_i}{k_i}\) and
\(t_i=\min(k_i,n_i-k_i)\). Over every nonzero abelian coefficient group,
the least detection probability for a nonzero polynomial of total degree
at most \(d\) is \[
 \min_{\substack{0\le e_i\le t_i\\\sum_i e_i\le d}}\ \prod_{i=1}^m\delta_i(e_i).
\] The same formula gives the smallest positive uncovered fraction for a
union of at most \(d\) affine hyperplanes in the product.
\end{corollary}

\begin{proof}
Over a field, choose in each stratum a basis of its function space
adapted to the increasing filtration by polynomial degree. Attach to
each element its least filtration degree. Products of these basis
elements whose degrees sum to at most \(d\) form a basis of the product
evaluation space of degree at most \(d\). Indeed products of the
single-stratum monomials span it, and linear independence holds in the
full tensor product. Expand a nonzero polynomial in the last stratum's
basis. If \(j\) is the largest appearing degree, the coefficient of a
selected term of degree \(j\) is a nonzero function of degree at most
\(d-j\) in the other strata. Wherever it is nonzero, the last-stratum
restriction is a nonzero function of degree at most \(j\). Independence
of the strata and induction give the asserted lower bound.

The ranks of each stratum's filtration in every degree are independent
of the field, by the rank lemma. Counting the tensor basis by degrees
gives the same property for the integral product evaluation matrix, so
the Smith form argument carries the lower bound to every abelian group.
The products of the integer-valued single-stratum extremizers take
values in \(\{0,1,-1\}\). Multiplying their values by a nonzero element
of \(G\) attains the probability bound. The single-stratum hyperplane
constructions together attain the covering bound.
\end{proof}

\subsection{The first generalized weights near full
degree}\label{the-first-generalized-weights-near-full-degree}

\begin{theorem}[First generalized weights]\label{index:theorem-940001}
At \(n=2k\), \(d=k-1\), with \(k\ge2\), the first \(k+2\) generalized
Hamming weights over any field satisfy \[
 d_r=2r\ (1\le r\le k),\qquad d_{k+1}=2k+1,\qquad d_{k+2}=2k+2 .
\] Here \(d_r\) is the minimum joint support of an \(r\)-dimensional
space.
\end{theorem}

\begin{proof}
Start at a nonzero value indexed by \(B\) and pair its \(k\) elements
uniformly with the \(k\) elements of its complement. Choosing one
element of each pair gives a Boolean cube through \(B\). Its alternating
\(k\)th difference vanishes, so every such cube contains a second
support point. A fixed point \(S\) differing from \(B\) by \(j\)
exchanges belongs to the cube with probability \(1/\binom{k}{j}\). Thus
if the support contains no pair of complements, it has at least \(k+1\)
points: all other probabilities are at most \(1/k\). Every complementary
pair supports a codeword, by the signed endpoint polynomial above with
\(d=k-1\).

If a set \(T\) contains \(a\) full complementary pairs and \(b\)
singletons, subtract suitable multiples of the independent pair words to
eliminate one coordinate from each full pair. The residual space is
supported on \(a+b\) points with no opposing pair. Its minimum distance
is at least \(k+1\), so Singleton's inequality bounds its dimension by
\(\max(0,a+b-k)\). Hence a dimension \(r\) supported on \(T\) satisfies
\[
 r\le a+\max(0,a+b-k),\qquad |T|\ge\min(2r,r+k).
\] Using \(r\) pair words attains this for \(r\le k\). For \(r=k+2\),
take all \(k+1\) bases that contain a fixed \((k-1)\)-subset and their
complements. The full pairs supply \(k+1\) independent words. The
monomial of that fixed subset supplies a further independent word since
its values are supported on exactly one member of each pair. This gives
\(2k+2\) points. Imposing a zero at one position gives dimension at
least \(k+1\) on \(2k+1\) points.
\end{proof}

\begin{theorem}[All minimum words two degrees below full degree]\label{index:theorem-940002}
Let $k\ge4$ and $d=k-2$ on $\Omega_{2k,k}$. Over every nonzero
abelian coefficient group the minimum words are precisely the
signed endpoint words on $k-1$ coordinates with a nonzero multiplier.
\end{theorem}
\begin{proof}
On the balanced \((2k,k)\) layer choose a random rooted
cube by the same rule. At distance \(j\) from \(B\) it includes each
\(S\) with probability \(1/\binom{k}{j}\). For degree \(d=k-2\), every
such cube has at least four nonzero values by the Boolean cube distance.
Indeed a nonzero degree-$e$ function on the $s$-cube has at least
$2^{s-e}$ nonzero values. For a nonconstant function take a nonzero first
difference and induct, since each nonzero difference uses a nonzero
endpoint. The constant case is immediate.
If \(B^c\) is absent, there must be at least \(3k\) other support
points. If \(B^c\) is present, there must be at least \(2k\) more. This
recovers the distance \(2k+2\) and gives a classification for \(k\ge4\).
For a fixed \(B\), equality in the probability bound forces every other
point outside its complementary pair to enter a rooted cube with
probability \(1/k\). Equality therefore forces antipodal closure and
every pair of distinct support points outside a complementary pair to
have Johnson distance \(1\) or \(k-1\). Orient the \(k\) other
complementary pairs to distance one from \(B\). Their mutual distances
are at most two and hence equal one. The resulting clique of \(k+1\)
points is a star of \(k\)-sets containing a fixed \((k-1)\)-set, or
consists of the \(k\)-subsets of a fixed \((k+1)\)-set. This elementary
Johnson clique description follows by comparing any two members
differing by a single exchange. Complementation interchanges the two
cases. On a cube rooted at a star member, the four support points are
\(0,e_i,\mathbf1-e_i,\mathbf1\) for some \(i\). A codimension-one cube
face fixing a bit other than \(i\) to zero forces the first two values
equal through the vanishing \((k-1)\)st finite difference. Every pair of
star members can be realized in this way by prescribing the partner on
their one exchange. The same applies to the complementary star. The face
with bit \(i\) fixed to zero then forces the two star values to differ
by the factor \((-1)^k\). This proves that all minimum words are scalar
signed endpoint words in this parameter range, including over abelian
coefficient groups.
\end{proof}

\begingroup
\definecolor{ink}{HTML}{185766}\definecolor{pale}{HTML}{E6F1EF}
\newcommand{\rref}[1]{\hyperref[#1]{\ref*{#1}}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{II. Decreasing weights on a hereditary family}}\begin{center}\large\bfseries II. Decreasing weights on a hereditary family\end{center}\nopagebreak\label{partII}

Let $H$ be a nonempty hereditary family of subsets of $[n]$. Thus $S\in H$ and $T\subseteq S$ imply $T\in H$. Give $H$ a probability mass function $w$ satisfying $w(T)\geq w(S)$ whenever $T\subseteq S$, and let $X$ have this law. The coordinates may be dependent.

Let $G$ be a nontrivial abelian group, written additively. On Boolean inputs a polynomial of degree at most $d$ with coefficients in $G$ is a function
\[
 f(S)=\sum_{\substack{A\subseteq S\\ |A|\le d}} c_A,\qquad c_A\in G.
\]
For field coefficients this gives the usual polynomial functions of degree at most $d$, since $x_i^2=x_i$ on Boolean inputs. Each coefficient attached to a face of $H$ is determined by the restriction of $f$ to $H$, by inclusion-exclusion.

\begin{theorem}\label{index:theorem-92002}\label{th:hereditary}
For every nonnegative integer $d$,
\[
 \min_{\substack{f\ne 0\text{ on }H\\ \deg(f)\le d}}
     \Pr[f(X)\ne 0]
   =\min_{\substack{A\in H\\|A|\le d}}\Pr[A\subseteq X].
\]
For a minimizing face $A$ and any $g\in G\setminus\{0\}$, the function $g\,\mathbf 1_{A\subseteq S}$ attains the minimum.
\end{theorem}

\begin{proof}
Choose an inclusion-maximal face $A$ with $c_A\ne0$. For every $T$ disjoint from $A$ with $T\cup A\in H$, compute the alternating sum
\[
 \sum_{U\subseteq A}(-1)^{|A|-|U|} f(T\cup U)
     =\sum_{A\subseteq B\subseteq A\cup T}c_B=c_A .
\]
For the first equality, the terms indexed by $B$ cancel in pairs whenever $B$ omits an element of $A$. The second equality follows from the maximality of $A$. Some $T\cup U$ in this Boolean interval therefore has $f(T\cup U)\ne0$. Its mass is at least $w(T\cup A)$. Distinct $T$ give disjoint intervals, because deleting $A$ recovers $T$ from every point of its interval. Summing over $T$ gives at least $\Pr[A\subseteq X]$. The stated function gives equality. 
\end{proof}

The proof constructs an injection from the feasible supersets $S$ of this particular $A$ to nonzeros of $f$, taking each $S$ to a subset of $S$. Once selected, this injection certifies the inequality simultaneously for all decreasing probability masses.

\begin{corollary}\label{index:corollary-92001}\label{cor:abelianrigidity}
Suppose $w$ is positive and strictly decreases on covers. For any abelian coefficient group $G$, the functions of minimum nonzero mass are exactly $g\,\mathbf1_{A\subseteq S}$ for minimizing faces $A$ and $g\ne0$.
More precisely, let $A$ be any maximal face with $c_A\ne0$, let $U=\{S\in H:A\subseteq S\}$ and let $D=\operatorname{supp} f$. If $\mu=\min_H w$ and $\eta$ is the least mass drop on a cover, then
\[
  w(D)-w(U)\ \ge\ \eta\,|U\setminus D|+\mu\bigl(|D|-|U|\bigr).
\]
For the one-point family the first summand is understood as zero.
\end{corollary}
\begin{proof}
In the interval argument select the top whenever it belongs to $D$. Each missing top requires a proper downward move and contributes at least $\eta$ to the excess. Every unused point of $D$ contributes at least $\mu$. Equality of $w(D)$ with the minimum forces $D=U$. The alternating sum in each interval then has just one nonzero term, its top value, which must equal $c_A$. The converse follows from Theorem~\ref{th:hereditary}.
\end{proof}

\begin{center}\small\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
Setting & Conclusion\\\midrule
Hereditary families & Theorem~\rref{th:hereditary} and Corollary~\rref{cor:abelianrigidity}. For abelian coefficients, one alternating sum determines the least mass and, for strict laws, every minimizer.\\
Finite Cartesian grids & Theorems~\rref{th:matching} and~\rref{th:cone}. A matching for each term order gives all decreasing-weight inequalities and their converse.\\
Lower evaluation sets & Theorem~\rref{th:hierarchy} and Corollary~\rref{th:minimizers}. Upper sets give every generalized weight and classify the minimizing spaces for strictly decreasing positive masses.\\
Rank-truncated grids & Theorems~\rref{th:ball} and~\rref{th:truncation}. The same Newton flag minimizes support for every rank and radius. Theorem~\rref{th:relativegrid} gives the relative weights for every pair of nested degree bounds.\\\bottomrule\end{tabularx}\end{center}

\begin{research}\label{index:research-92001}
What are the generalized Hamming weights of the slice evaluation code over an arbitrary finite field, including the middle slice in small characteristic?
\end{research}

\section{Point masses and containment probabilities}

\textbf{Biased independent bits.} For a full Boolean cube with arbitrary independent Bernoulli coordinates, put $q_i=\min\{\Pr[X_i=0],\Pr[X_i=1]\}$. Complement coordinates so that 1 is always a least likely value. This preserves Boolean degree, and the resulting product mass decreases under inclusion. For $0\le d\le n$, if $q_{(1)}\le\cdots\le q_{(n)}$, the least nonvanishing probability equals $\prod_{i=1}^d q_{(i)}$. With degenerate marginals the statement tests $f\ne0$ on the whole formal cube. The empty product equals one.

\textbf{Dependent random matchings.} Give the empty matching of $K_4$ mass $3/18$, each of its six single edges mass $2/18$, and each of its three perfect matchings mass $1/18$. Every edge belongs to exactly one perfect matching. Theorem~\ref{th:hereditary} gives minimum nonvanishing probability $3/18$ for a nonzero affine function on these ten matchings. The edge indicator attains it. More generally, for matchings of any finite graph with a decreasing mass function, the degree-$d$ answer is the least containment probability of a feasible matching with at most $d$ edges. The same formula applies to forests and to independent sets of a matroid.

\section{From evaluations to upper sets}

Fix a field $K$ and an ordered list of $m_i$ distinct elements $t_{i,0},\ldots,t_{i,m_i-1}$ of $K$ in each of $n$ coordinates. Use $B=\prod_i\{0,\ldots,m_i-1\}$ to index the product grid, and write $t_z=(t_{1,z_1},\ldots,t_{n,z_n})$. The order on $B$ is coordinatewise. A lower set contains every element below each of its members. The ordering of the nodes in a coordinate is a choice, including over an unordered field. A weight is a function $w:B\to\mathbb R$, and $w(S)=\sum_{z\in S}w(z)$.

\begin{theorem}\label{index:theorem-92003}\label{th:matching}
For $Z\subseteq B$, let $I(Z)$ be the ideal of polynomials vanishing at every $t_z$ for $z\in Z$. For any fixed monomial order, let $D_Z$ be the exponent set of monomials outside the initial ideal of $I(Z)$. There is a bijection $\phi:D_Z\to Z$ such that $a\le\phi(a)$ for all $a$. Consequently every decreasing weight satisfies $w(Z)\le w(D_Z)$. The same bijection works for all such weights. The empty set is allowed throughout.
\end{theorem}

\begin{proof}
For $a\in B$ define the multivariate Newton polynomial

\[N_a(x)=\prod_{i=1}^n\prod_{j=0}^{a_i-1}(x_i-t_{i,j}).\]

Its leading monomial is $x^a$ for every term order. Every other exponent is strictly below $a$ coordinatewise. On the grid, $N_a(t_z)\ne0$ exactly when $a\le z$. The grid equations imply $D_Z\subseteq B$, and $D_Z$ is a lower set. The standard-monomial basis theorem and interpolation on the finite set $Z$ show that $\{x^a:a\in D_Z\}$ is a basis for $K^Z$. Unitriangular change of basis gives the same assertion for $\{N_a:a\in D_Z\}$. Thus the square evaluation matrix $(N_a(t_z))_{z\in Z,a\in D_Z}$ is invertible. Some term in its determinant expansion is nonzero, yielding the required bijection. Decrease of $w$ gives the inequality term by term. 
\end{proof}

Equivalently, for every lower set $E\subseteq B$, one has $|Z\cap E|\le |D_Z\cap E|$. The same statement with equality of cardinalities and reversed roles gives a matching from $B\setminus D_Z$ to $B\setminus Z$ that moves downward. Indeed, for every upper set $U$, $|(B\setminus D_Z)\cap U|\ge |(B\setminus Z)\cap U|$. Hall's theorem, or its corresponding formulation for lower sets, gives the matching. Equality in the weighted inequality for a given $w$ holds precisely when $w(a)=w(\phi(a))$ for every $a$ in any one such matching. If $w$ drops strictly on every cover, equality holds precisely for $Z=D_Z$.

\begin{theorem}\label{index:theorem-92004}\label{th:cone}
For any fixed monomial order, $w(Z)\le w(D_Z)$ for every $Z\subseteq B$ if and only if $w(b)\ge w(b+e_i)$ at every cover of the grid. This characterization holds for real weights of either sign.
\end{theorem}

\begin{proof}
Theorem~\ref{th:matching} proves sufficiency. For a cover $b<c=b+e_i$, let $P=\{a:a\le c\}$ and $Z=P\setminus\{b\}$. We claim $D_Z=P\setminus\{c\}$ for every monomial order. For each $j$, the univariate polynomial $\prod_{k=0}^{c_j}(x_j-t_{j,k})$ vanishes on $Z$, excluding all exponents outside $P$. Both $N_c$ and $N_b$ vanish on $Z\setminus\{c\}$, and $N_b(t_c)\ne0$. The polynomial $N_c-[N_c(t_c)/N_b(t_c)]N_b$ vanishes on $Z$ and has leading exponent $c$. The surviving set $P\setminus\{c\}$ has cardinality $|Z|$, so it is the standard set. The inequality for these two sets reads $w(c)\le w(b)$. 
\end{proof}

\begin{theorem}\label{index:theorem-92005}\label{th:hierarchy}
Let $L\subseteq H\subseteq B$ be lower sets. Define $C(H,L)$ as the space of functions on $H$ spanned over $K$ by evaluations of $x^a$ for $a\in L$. Let $w:H\to\mathbb R_{\ge0}$ be coordinatewise decreasing. The support of a subspace $V$ consists of the points where at least one member of $V$ is nonzero. For $1\le r\le |L|$,

\[\min_{V\subseteq C(H,L),\,\dim_K V=r}w(\operatorname{supp}V)
=\min_{A\subseteq L,\,|A|=r} w(\{z\in H:\text{ some }a\in A\text{ satisfies }a\le z\}).\]

For every fixed set $A$ of distinct leading exponents, the corresponding Newton span attains the upper-set bound simultaneously for all decreasing weights. The minimizing $A$ for the unconstrained problem can depend on $w$.
\end{theorem}

\begin{proof}
Since $H$ is lower, the matrix $(N_a(t_z))_{a,z\in H}$ is triangular in any linear extension of the coordinatewise order, and its diagonal entries are nonzero. This proves $\dim C(H,L)=|L|$. Also $D_H=H$ for all term orders. Indeed if $a\notin H$ is in the grid, then $N_a$ vanishes on $H$ and has leading monomial $x^a$. The coordinate grid equations exclude exponents outside $B$. Since $|D_H|=|H|$, this proves the claim.

Represent the members of an $r$-dimensional subspace $V$ by their unique polynomials in the span of the monomials indexed by $L$, and choose an echelon basis with distinct leading exponents $A\subseteq L$. Let $Z$ be the common zero set in $H$. Since $I(H)\subseteq I(Z)$ and every echelon polynomial belongs to $I(Z)$, one has $D_Z\subseteq H\setminus\uparrow A$, with the upper set taken in $H$. Theorem~\ref{th:matching} gives $w(Z)\le w(D_Z)\le w(H\setminus\uparrow A)$. This proves the lower bound. For any $A\subseteq L$, the Newton polynomials indexed by $A$ belong to the same code, are linearly independent, have those leading exponents, and their joint support is exactly $\uparrow A$. 
\end{proof}

\begin{corollary}\label{index:corollary-92002}\label{th:minimizers}
Suppose $w$ is positive at every point and drops strictly on every cover of $H$. Then every minimizing $r$-dimensional subspace in Theorem~\ref{th:hierarchy} is the span of the Newton polynomials indexed by an upper set $A$ in the induced order on $L$, with $|A|=r$. Its support is the upper closure of $A$ in $H$. Conversely every such $A$ of minimal upper-closure weight gives a minimizing subspace. Several index sets can tie.
\end{corollary}

\begin{proof}
Choose echelon leaders for a minimizing subspace as in Theorem~\ref{th:hierarchy}. All inequalities in that proof are equalities. Strict decrease in Theorem~\ref{th:matching} forces $Z=D_Z$, and positivity forces $D_Z=H\setminus\uparrow A$. Write $U=\uparrow A$. The subspace of all codewords supported on $U$ has the basis $\{N_b:b\in L\cap U\}$. Indeed, these polynomials vanish off $U$, while on its lower complement the Newton evaluation matrix forces all coefficients there to vanish, successively in a linear extension. If this subspace had dimension greater than $r$, then imposing a zero at any one point of $U$ would leave dimension at least $r$. Some $r$-dimensional space would then have smaller support weight, by positivity. Therefore $|L\cap U|=r$, so $A=L\cap U$ and the original minimizer is the entire span just described. The converse follows from Theorem~\ref{th:hierarchy}. 
\end{proof}

For the ten matchings of $K_4$ above, the joint support masses of independent affine functions give the hierarchy

\[
                (3,5,8,10,13,15,18)/18.
\]

By Theorem~\ref{th:hierarchy}, minimize the union of the upper sets of $r$ faces of size at most one. For $1\le r\le6$, including the empty face gives the entire domain. Among $r$ single edges the smallest number of perfect matchings that contain at least one of them is $\lceil r/2\rceil$, since the three perfect matchings partition the six edges into pairs. Their upper sets therefore have minimum weight $(2r+\lceil r/2\rceil)/18$. The seventh value uses the full affine code.

\begin{corollary}\label{index:corollary-92003}\label{cor:relative}
Let $L_0\subset L\subseteq H$ be lower sets as in Theorem~\ref{th:hierarchy}.
Suppose a monomial order places every element of $L_0$ before every element of $L\setminus L_0$.
Among all $r$-dimensional subspaces $V\subseteq C(H,L)$ with $V\cap C(H,L_0)=0$, the minimum joint support mass is
\[
 \min_{\substack{A\subseteq L\setminus L_0\\ |A|=r}}w(\uparrow_H A),
 \qquad 1\le r\le |L|-|L_0|.
\]
If the mass is positive and strictly decreases on covers, the minimizers are precisely the Newton spans for those upper sets $A$ of $L$ disjoint from $L_0$ which attain this minimum.
\end{corollary}
\begin{proof}
Echelon reduction with the given order gives $r$ distinct leading exponents outside $L_0$: a row whose leader belonged to $L_0$ would give a nonzero member of the intersection. The determinant argument of Theorem~\ref{th:hierarchy} gives the lower bound; the Newton span for any $A\subseteq L\setminus L_0$ attains its own shadow and meets the lower code trivially. For strict weights equality forces the support to be $U=\uparrow_H A$. The full code subspace supported on $U$ has basis $N_b$ for $b\in L\cap U$, all outside $L_0$ since $L_0$ is lower. If $|L\cap U|>r$, imposing one additional zero still leaves an admissible $r$-dimensional subspace. Positivity contradicts minimality, so $A=L\cap U$.
\end{proof}

\section{Generalized Hamming weights on a Boolean ball}

Let $B_h=\{S\subseteq[n]:|S|\le h\}$. Identify $S$ with its indicator vector in $K^n$, where $K$ is any field. For $0\le d\le h\le n$, let $C_{d,h}$ be the code of functions on $B_h$ represented by polynomials of total degree at most $d$. Write $x_A=\prod_{i\in A}x_i$. The monomials $x_A$, $A\in B_d$, are a basis because their evaluation matrix on $B_d$ is the triangular inclusion matrix. The $r$-th generalized Hamming weight $d_r(C_{d,h})$ is the least size of the union of the supports of an $r$-dimensional subspace.

\begin{theorem}\label{index:theorem-92006}\label{th:ball}
Give each set its binary integer value $v(S)=\sum_{i\in S}2^{n-i}$, and let $A_r$ be the $r$-th set in $B_d$ in decreasing order of this value. For $1\le r\le |B_d|$,

\[
d_r(C_{d,h})=\#\{S\in B_h:v(S)\ge v(A_r)\}.
\]

The subspaces $\operatorname{span}(x_{A_1},\ldots,x_{A_r})$ attain the formula for every $r$ and every $h\ge d$. Thus the answer is obtained by listing the masks of weight at most $h$ in decreasing order and reading off the positions occupied by masks of weight at most $d$.
\end{theorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=.87cm,y=1cm,every node/.style={inner sep=1pt}]
\node[font=\scriptsize\ttfamily] at (1,0) {1110};
\node[font=\scriptsize] at (1,-.43) {1};
\node[font=\scriptsize\ttfamily] at (2,0) {1101};
\node[font=\scriptsize] at (2,-.43) {2};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (2.57,-.18) rectangle (3.43,.18);
\node[font=\scriptsize\ttfamily] at (3,0) {1100};
\node[font=\scriptsize] at (3,-.43) {3};
\node[font=\scriptsize\ttfamily] at (4,0) {1011};
\node[font=\scriptsize] at (4,-.43) {4};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (4.57,-.18) rectangle (5.43,.18);
\node[font=\scriptsize\ttfamily] at (5,0) {1010};
\node[font=\scriptsize] at (5,-.43) {5};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (5.57,-.18) rectangle (6.43,.18);
\node[font=\scriptsize\ttfamily] at (6,0) {1001};
\node[font=\scriptsize] at (6,-.43) {6};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (6.57,-.18) rectangle (7.43,.18);
\node[font=\scriptsize\ttfamily] at (7,0) {1000};
\node[font=\scriptsize] at (7,-.43) {7};
\node[font=\scriptsize\ttfamily] at (8,0) {0111};
\node[font=\scriptsize] at (8,-.43) {8};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (8.57,-.18) rectangle (9.43,.18);
\node[font=\scriptsize\ttfamily] at (9,0) {0110};
\node[font=\scriptsize] at (9,-.43) {9};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (9.57,-.18) rectangle (10.43,.18);
\node[font=\scriptsize\ttfamily] at (10,0) {0101};
\node[font=\scriptsize] at (10,-.43) {10};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (10.57,-.18) rectangle (11.43,.18);
\node[font=\scriptsize\ttfamily] at (11,0) {0100};
\node[font=\scriptsize] at (11,-.43) {11};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (11.57,-.18) rectangle (12.43,.18);
\node[font=\scriptsize\ttfamily] at (12,0) {0011};
\node[font=\scriptsize] at (12,-.43) {12};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (12.57,-.18) rectangle (13.43,.18);
\node[font=\scriptsize\ttfamily] at (13,0) {0010};
\node[font=\scriptsize] at (13,-.43) {13};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (13.57,-.18) rectangle (14.43,.18);
\node[font=\scriptsize\ttfamily] at (14,0) {0001};
\node[font=\scriptsize] at (14,-.43) {14};
\filldraw[fill=pale,draw=ink,rounded corners=1pt] (14.57,-.18) rectangle (15.43,.18);
\node[font=\scriptsize\ttfamily] at (15,0) {0000};
\node[font=\scriptsize] at (15,-.43) {15};
\end{tikzpicture}
\caption{The radius-three ball in four variables in decreasing binary order. The eleven outlined masks have weight at most two. Their positions give the generalized weights in degree at most two, namely $3,5,6,7,9,10,11,\allowbreak12,13,14,15$.}\label{fig:masks}
\end{figure}

\begin{proof}
For a family $F$ let $F^\uparrow$ consist of its supersets. Theorem~\ref{th:hierarchy} reduces the minimum to $|F^\uparrow\cap B_h|$ over $r$-element families in $B_d$. We may minimize over the families $U\subseteq B_d$ of size $r$ closed under taking supersets within $B_d$. Indeed, from $F^\uparrow\cap B_d$ take the first $r$ members of any inclusion-decreasing linear extension. The resulting upper family has no larger support.

Let $\mathcal D=\binom{[n]}d$. Put $D=U\cap\mathcal D$, $t=|D|$. For $k>d$, the $k$-sets of $U^\uparrow$ are precisely the $k$-supersets of members of $D$. For $j<d$, any $j$-subset of a member of $\mathcal D\setminus D$ is forbidden from $U$. These observations permit a separate application of the Kruskal--Katona lower-shadow theorem above and below rank $d$ \cite[Sec.~10.4]{Jukna}.

Let $S_t$ be the $t$ largest members of $\mathcal D$ in binary order. For the order conversions, let $R$ reverse the ground-set labels and let $C(A)=[n]\setminus A$ complement each set. Increasing colex order puts $P$ before $Q$ when the largest element of their symmetric difference belongs to $Q$. The map $R$ carries increasing binary order into increasing colex order, since a first difference becomes a last difference. The map $RC$ consequently carries decreasing binary order into increasing colex order. Thus $RC(S_t)$ is colex-initial at rank $n-d$. Complementation turns $k$-supersets into $(n-k)$-subsets, so the iterated Kruskal--Katona theorem says that $S_t$ minimizes the number of $k$-supersets for each $k>d$ among all $t$-element $d$-families. Also $R(\mathcal D\setminus S_t)$ is colex-initial at rank $d$, so $\mathcal D\setminus S_t$ minimizes its $j$-subsets for each $j<d$. It follows that
\[
r\le |I_t|,\qquad
I_t=\{A\in B_d:\text{ every }d\text{-superset of }A\text{ belongs to }S_t\}.
\]

The smallest binary mask of weight $d$ whose value is at least $v(A)$, for $A\in B_d$, is its smallest $d$-superset. To obtain it, fill the $d-|A|$ rightmost zero bits of $A$. For a verification, if filling was necessary, let $p$ be the leftmost newly filled bit. All bits to its right are now one, and the prefix before $p$ agrees with $A$. Any intervening mask must have this prefix. If its bit at $p$ is one, it has fewer than $d$ ones unless all later bits are one. If its bit at $p$ is zero, even filling all later positions gives fewer than $d$ ones. Hence no smaller intervening mask has weight $d$.

Consequently $I_t$ is the initial segment of $B_d$ in decreasing binary order terminating just before the $(t+1)$-st $d$-set. For $t=|\mathcal D|$ it is all of $B_d$. Set $P_r=\{A_1,\ldots,A_r\}$ and $t_*=|P_r\cap\mathcal D|$. Since $r\le |I_t|$, the initial segment $P_r$ lies in $I_t$, which implies $t_*\le t$. The family $P_r$ is upper in $B_d$ and has $d$-layer $S_{t_*}$. The first shadow inequality and $S_{t_*}\subseteq S_t$ give
\[
 |P_r^\uparrow\cap\tbinom{[n]}k|\le |U^\uparrow\cap\tbinom{[n]}k|\qquad(d<k\le h).
\]
Both upper closures have exactly $r$ members in $B_d$. Summing proves that $P_r$ attains the minimum.

Finally an $S\in B_h$ with $v(S)\ge v(A_r)$ contains a member of $P_r$. For $|S|\le d$ take $S$ itself. Otherwise retain only the $d$ leftmost ones of $S$. This gives the largest mask of weight at most $d$ whose value does not exceed $v(S)$: every mask strictly between it and $S$ has all those first $d$ ones and at least one more. Its value is therefore at least $v(A_r)$. Every superset of a member of $P_r$ has value at least $v(A_r)$, proving the count. 
\end{proof}

Taking $r=1$, the first $d$ bits are one and the remaining bits are arbitrary up to weight $h-d$. Therefore
\[
d_1(C_{d,h})=\sum_{i=0}^{h-d}\binom{n-d}{i}.
\]
This gives the equality sought by Berg and Wakefield \cite{Berg} for binary skeleton simplicial evaluation codes. In the arXiv version of Conjecture 3.7, the displayed sum begins at $i=1$. The sum beginning at $i=0$ is their upper bound in Lemma 2.2 and gives the value in their Hamming-code example, Proposition 4.1. For $d=h$, the distance is one.

For $d\ge h$, evaluation on the ball is surjective and the minimum distance is one. For $d\le h$ the first weight also follows from Theorem~\ref{th:hereditary}, since a $d$-face has precisely the displayed number of supersets and every smaller face lies in a $d$-face.

\section{The lexicographic flag on a rank-truncated Cartesian grid}

\begin{theorem}\label{index:theorem-92007}\label{th:truncation}
Let $F=\prod_{i=1}^m\{0,\ldots,s_i-1\}$ with $1\le s_1\le\cdots\le s_m$. Choose $s_i$ distinct ordered nodes in each coordinate over any field. The vector $a\in F$ indexes the grid point with coordinate indices $a_i$. Write $F_j=\{a\in F:\sum_i a_i=j\}$ and $F_{\le j}=\bigcup_{u\le j}F_u$. Let $0\le d\le h\le\sum_i(s_i-1)$, and evaluate polynomials of total degree at most $d$ on the nodes indexed by $F_{\le h}$. If $a_r$ is the $r$-th vector of $F_{\le d}$ in descending lexicographic order, then the $r$-th generalized Hamming weight is
\[
\#\{z\in F_{\le h}:z\ge_{\mathrm{lex}}a_r\}.
\]
The nested spans of the first $r$ multivariate Newton polynomials attain the bound simultaneously for every $h\ge d$.
\end{theorem}

We prove the absolute formula together with its relative version. Write $C_{j,h}$ for the code of degree at most $j$ on $F_{\le h}$, and put $C_{-1,h}=0$. For $C'\subseteq C$, the $r$-th relative generalized Hamming weight $M_r(C,C')$ is the minimum support size of an $r$-dimensional subspace of $C$ that intersects $C'$ trivially.

\begin{theorem}\label{index:theorem-92008}\label{th:relativegrid}
Under the grid hypotheses of Theorem~\ref{th:truncation}, fix $-1\le e<d\le h$. Write $|z|=\sum_i z_i$. If $a_r$ is the $r$-th vector in the band $e<|a|\le d$ in descending lexicographic order, then
\[
 M_r(C_{d,h},C_{e,h})=
 \#\{z\in F:e<|z|\le h,\ z\ge_{\rm lex}a_r\}
 \qquad(1\le r\le |F_{\le d}\setminus F_{\le e}|).
\]
For fixed $e,d$, the spans of $N_{a_1},\ldots,N_{a_r}$ attain these values for every $r$ and every $h\ge d$. At full radius the formula is Datta's relative-weight theorem \cite[Th.~4.3]{Datta}; for $e=-1$ it gives Theorem~\ref{th:truncation}.
\end{theorem}

\begin{proof}
Division by the grid equations preserves total degree, and Newton interpolation on the lower evaluation set gives the monomial basis indexed by $F_{\le d}$. A graded order separates the degrees $\le e$ from the rest. By Corollary~\ref{cor:relative} it suffices to minimize the cardinality of the upper closure, through rank $h$, of $r$ exponents in the band. We can assume these exponents form an upper set $U$ within the band. Indeed, take the first $r$ entries of their closure in the band in any order that lists larger elements before smaller ones. This can only reduce their support.

Let $M=\{a_1,\dots,a_r\}$ and put $U_j=U\cap F_j$, $M_j=M\cap F_j$. For $T\subseteq F_j$ let $\Delta_k T$ consist of the elements of $F_k$ above some element of $T$. We first show $|U_d|\ge |M_d|$. Otherwise $|U_u|>|M_u|$ for some $e<u<d$. Let $S$ comprise the first $|M_u|+1$ elements of $F_u$ in descending lexicographic order. Datta's layer comparison \cite[Lemma~3.5]{Datta} and the Clements--Lindstr\"om shadow inequality \cite[Cor.~3.3(a)]{Datta} give
\[
 |M_d|\le |\Delta_d S|\le |\Delta_d U_u|\le |U_d|.
\]
When $u=0$, membership of the zero vector already forces $U$ to be the entire band. This proves the comparison in every case.

The shadow at any rank $k>d$ is determined by the rank-$d$ layer, since a coordinatewise interval in a box has points at every intermediate rank. As $M_d$ is a lexicographic initial segment, the same fixed-layer shadow inequality gives
\[
 |\Delta_k M_d|\le |\Delta_k U_d|\qquad(d<k\le h).
\]
Both upper families contain exactly $r$ points at ranks $\le d$. Thus $M$ minimizes the sum through every radius $h$.

To read off its size, start with the absolute lexicographic segment through $a_r$ in $F_{\le d}$. Removing entries of rank $\le e$ gives $M$. An element $z$ with $|z|>d$ and $z\ge_{\rm lex}a_r$ remains in its shadow: retain the first $d$ units in the coordinates of $z$, scanning from left to right. The resulting vector is the largest vector of rank at most $d$ lexicographically bounded by $z$ (the first coordinate at which there is a choice exhausts the remaining budget). It is at least $a_r$ and has rank $d>e$. Within ranks $\le d$, the shadow is precisely $M$. Restricting to $F_{\le h}$ now gives the displayed count.
\end{proof}

\begin{figure}[ht]\centering\small
\begin{minipage}{.34\linewidth}\centering
\begin{tikzpicture}[x=1.55cm,y=1cm]
\coordinate (a) at (0,1);\coordinate(b) at (1,1);\coordinate(c) at (1,0);\coordinate(d) at(0,0);
\draw[gray,densely dashed] (b)--(d) (c)--(d);
\draw[ink,line width=1pt] (a)--(b)--(c)--(a)--(d);
\foreach \v/\n in {a/1,b/2,c/3,d/4}{\node[draw,fill=white,circle,inner sep=1.3pt,font=\scriptsize] at (\v){\n};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.62\linewidth}\centering
\begin{tabular}{@{}lrrr@{}}\toprule
Radius $h$ & 2 & 3 & 4\\\midrule
Absolute fourth weight & 4 & 7 & 8\\
Relative to degree one & 4 & 8 & 9\\\bottomrule
\end{tabular}
\end{minipage}
\caption{Four variables, degree two. The solid edges are the first four quadratic masks $12,13,14,23$. Their monomials are independent modulo affine functions. They cover four pairs, all four triples and the four-element set. In the absolute problem the fourth pivot is $x_1$, and the support consists of the sets containing $1$.}\label{fig:relative}
\end{figure}

\paragraph{Checking the relative weights by evaluation.}\hypertarget{check:relative-ranks}{}
Let $Z$ be a set of coordinates on which a subspace must vanish. Write
$k_j=\dim C_{j,h}$ and $R_j(Z)$ for the rank of its evaluation matrix on $Z$.
The largest dimension of a subspace of $C_{d,h}$ vanishing on $Z$ and
meeting $C_{e,h}$ trivially is
\[
 (k_d-R_d(Z))-(k_e-R_e(Z)).
\]
Indeed these are the dimensions of two nested kernels; any vector-space
complement realizes the difference. Maximizing $|Z|$ subject to this
difference being at least $r$ checks the relative weights directly. For
four Boolean coordinates at radius three, the relative weights of
quadratics modulo affine functions are $(3,5,6,8,9,10)$ over both
$\mathbb F_2$ and $\mathbb F_3$. For the grid with sides $(2,2,3)$
at full radius, cubics modulo affine functions give $(2,3,4,5,6,7,8)$
over $\mathbb F_3$ and $\mathbb F_5$. These computations use only
ranks of evaluation matrices and do not assume the shadow formula.

\begin{research}\label{index:research-92002}
Which weighted hereditary families have dimension-free stability for near-minimal supports uniformly over all finite abelian coefficient groups?
\end{research}

\section{Relation to earlier results}

For the uniform full cube the one-function distance over abelian groups is recorded in \cite[Theorem~4]{Amireddy}. Wei determined the generalized weights of binary Reed--Muller codes \cite{Wei}, and Heijnen and Pellikaan gave the lexicographic description for $q$-ary Reed--Muller codes \cite{HP}. Beelen and Datta computed the hierarchy on the full Cartesian grid \cite{BD}, and Datta treated relative weights there \cite{Datta}. Theorem~\ref{th:truncation} uses their fixed-layer inequalities before summing, so the upper limit in the shadow count can be any $h\ge d$.

Srinivasan, Tripathi and Venkitesh prove the one-polynomial upper-shadow bound on a full Cartesian grid \cite[Lemma~2]{STV}. Kopparty, Kumar and Sha use shifts on lower evaluation sets \cite[Sec.~4]{KKS}. On a Boolean ball the exponent set in Theorem~\ref{th:hierarchy} consists of feasible squarefree exponents. The one-function formula therefore counts supersets of a feasible face. Mészáros relates standard monomials to combinatorial shifting \cite{Mes}.

The simultaneous inequalities in Theorem~\ref{th:matching} also follow directly from ordinary footprints. For any lower set $E$, ideal inclusion gives $D_{Z\cap E}\subseteq D_Z\cap D_E=D_Z\cap E$. Hence $|Z\cap E|\le |D_Z\cap E|$. A decreasing nonnegative weight is a nonnegative linear combination of indicators of its lower superlevel sets, so their counting inequalities imply the weighted inequality. Hall's theorem recovers the matching from the same family of inequalities.
\par\endgroup

\end{document}